\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,mathtools,amssymb,booktabs,microtype}
\usepackage[a4paper,margin=29mm,top=25mm,bottom=26mm]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={The representation dimension of Fp[Cp x Cp]}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\repdim}{repdim}
\DeclareMathOperator{\gldim}{gldim}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\radc}{rad}
\DeclareMathOperator{\add}{add}
\newcommand{\F}{\mathbb F}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\makeatletter
\def\@settitle{\begin{center}\large\bfseries\@title\end{center}}
\makeatother
\title[{The representation dimension of $\F_p[C_p\times C_p]$}]{The representation dimension of \(\F_p[C_p\times C_p]\)}
\date{}
\begin{document}
\begin{abstract}
Let \(C_p\) be cyclic of prime order \(p\). We prove that the representation
dimension of \(\F_p[C_p\times C_p]\) is three for \(p=2,3\) and four for
\(p\ge5\). The same formula holds over the algebraic closure of \(\F_p\).
For \(p\ge5\), a two-parameter matrix factorization gives a pair of maps
whose composite is nonzero in the stable category. A coefficient identity
rules out a one-step resolution by any generator-cogenerator. The direct
sum of the \(p^2\) rectangular cyclic quotients attains the upper bound.
In characteristic three we give a proof using the finite classification
of pairs of invariant subspaces of a cube-zero operator. We also verify
an explicit 135-dimensional Auslander generator by computing the minimal
projective resolutions of all 21 simple modules of its endomorphism algebra.
\end{abstract}
\subjclass[2020]{Primary 16G10; Secondary 16E10, 20C05}

\keywords{Representation dimension, Auslander generators,
	modular group algebras, elementary abelian $p$-groups,
	stable module categories, matrix factorizations}
\maketitle

\section{Introduction}
Let \(k\) be a field and \(B\) a finite-dimensional \(k\)-algebra. Write
\(\add M\) for the direct summands of finite direct sums of a module \(M\).
Auslander's representation dimension is
\[
 \repdim B=\inf_M\gldim\End_B(M),
\]
where \(M\) runs through the finite-dimensional generator-cogenerators
\cite{Auslander}. A module attaining the infimum is an \emph{Auslander
generator}. For a group algebra, which is symmetric, it suffices for
the generator-cogenerator condition that \(B\in\add M\).

For an elementary abelian group of rank \(n\), Oppermann's lower bound
and Xi's tensor product bound give
\(n+1\le\repdim k[(C_p)^n]\le2n\) over a perfect field of characteristic
\(p\) \cite[Corollary~1]{OppGroup}, \cite[Section~3]{Xi}.
The bounds leave two possibilities in rank two. Holm explicitly asked
for the value in characteristic three \cite[Problem~2]{Holm}.
Holm and Hu's construction for \(k[x,y]/(x^2,y^n)\) provides a related
family of representation dimension three \cite{HolmHu}.

\begin{theorem}\label{thm:main}
Let \(p\) be a prime and take \(k=\F_p\) or \(k=\overline{\F}_p\). Then
\[
 \repdim k[C_p\times C_p]=
 \begin{cases}
  3,&p=2\ \text{or}\ p=3,\\
  4,&p\ge5.
 \end{cases}
\]
When \(p\ge5\), identify \(B=k[C_p\times C_p]\) with
\(k[x,y]/(x^p,y^p)\). An Auslander generator is
\[
                M_{\rm rect}=\bigoplus_{1\le i,j\le p} B/(x^i,y^j).
\]
In characteristic three the 135-dimensional module in
Appendix~\ref{sec:certificate} is an Auslander generator over both fields.
\end{theorem}

The proof separates a lower bound for \emph{every} generator-cogenerator
from the calculation for a particular one. In large characteristic the
obstruction is already visible in a two-generated module over a rational
function field. In characteristic three that obstruction factors through
a free module. A finite category of invariant flags then supplies the
short resolutions needed for the opposite conclusion. The case \(p=2\)
is Rouquier's exterior algebra theorem \cite{RouquierExt}.

\subsection*{Origin of the derivative argument}
The immediate source is the unpublished note \cite[Sections~3 and~5]{Note}.
For a rank-three group in characteristic three it differentiates a matrix
embedding \(i\), composes with the cokernel projection \(\pi\), and uses
the product rule to show that \(\pi(\partial i)\) vanishes stably after
precomposition from a module defined over the ground field. We use this
construction with two parameters. The matrices in \eqref{eq:pq} and
the coefficient test \eqref{eq:coeff} give the rank-two calculation.
There are related constructions in the literature. Oppermann composes
the morphisms associated with first-order changes of parameters in
families of complexes \cite[Section~5, Corollary~5.1]{OppLower}.
For a matrix factorization with a chosen basis, the entrywise differential
of its matrix represents the relative Atiyah class up to sign
\cite[Remark~9.3 of the preprint]{DM}. We prove the required vanishing
and nonvanishing directly.

\section{Approximation and extension of the ground field}
All modules below are finite-dimensional. For the group algebras we use
left modules, and for endomorphism algebras we use right modules.
If \(N\) is a generator-cogenerator for \(B\), Auslander's criterion
\cite[Lemma~1]{DR} gives the equivalence
\begin{equation}\label{eq:aus}
 \begin{aligned}
 \gldim\End_B(N)\le3
 \quad\Longleftrightarrow\quad&
 \text{each \(X\) admits an exact sequence }0\to N_1\to N_0\to X\to0\\[-1pt]
 &\text{with \(N_i\in\add N\), exact under \(\Hom_B(N,-)\).}
 \end{aligned}
\end{equation}
We use the forward implication in Section~\ref{sec:large} and the reverse
implication in Section~\ref{sec:small}.

\begin{lemma}\label{lem:base}
Let \(A\) be a finite-dimensional algebra over a perfect field \(k\), and
let \(L/k\) be any field extension. Then
\[
  \gldim(L\otimes_k A)=\gldim A,\qquad
  L\otimes_k\End_A(N)\cong\End_{L\otimes A}(L\otimes_k N).
\]
\end{lemma}
\begin{proof}
Put \(J=\radc A\). Since \(A/J\) is separable over \(k\),
\(L\otimes_k(A/J)\) is semisimple. The ideal \(L\otimes_k J\) is
nilpotent, so it is the radical of \(L\otimes_k A\).
A minimal projective resolution of \(A/J\) stays exact, with projective
terms, after tensoring with \(L\). Its differentials still have image
in the radical of their target, so the resolution remains minimal.
Faithful flatness preserves its length, including infinite length.
On each side this is the global dimension, since the semisimple
quotient contains every simple module. The Hom identity follows by
tensoring the kernel of the linear system defining an \(A\)-module map.
For general base-extension results in this setting see Jensen and
Lenzing \cite{JL}.
\end{proof}

If \(B=k[C_p\times C_p]\) and \(B\in\add N\), the extended module
is again a generator-cogenerator. Thus Lemma~\ref{lem:base} transfers
the upper bound supplied by \(N\) to \(L\). To establish equality of
\emph{representation} dimensions we will also prove the lower bound for
all generator-cogenerators over the larger field. In particular no
descent of arbitrary modules over \(\overline{\F}_p\) is required.

\section{A two-parameter obstruction for \texorpdfstring{\(p\ge5\)}{p >= 5}}\label{sec:large}
Let \(k\) be either of the fields of Theorem~\ref{thm:main}. Write
\(x=g-1\), \(y=h-1\) for generators \(g,h\) of the cyclic factors.
Then \(B=k[x,y]/(x^p,y^p)\). Let \(F=k(s,t)\), \(D=F[x]/(x^p)\),
\(R=F\otimes_k B\), and \(z=y+sx\). Since \(z^p=y^p+s^px^p=0\),
the inverse substitution \(y=z-sx\) gives \(R=D[z]/(z^p)\).

\subsection{The periodic modules}
Consider the following matrices over \(D[z]\):
\begin{equation}\label{eq:pq}
 P=\begin{pmatrix}z&-t x^{p-2}\\-x^2&z^{p-1}\end{pmatrix},
 \qquad
 Q=\begin{pmatrix}z^{p-1}&t x^{p-2}\\x^2&z\end{pmatrix}.
\end{equation}
They satisfy \(PQ=QP=z^p I\). Over \(R\) this gives
\(\ker P=\im Q\) and \(\ker Q=\im P\). Indeed, lift a vector in
\(\ker P\) to \(\xi\in D[z]^2\) and write \(P\xi=z^p\eta\).
Multiplying by \(Q\) gives \(\xi=Q\eta\), since \(z^p\) is a
nonzerodivisor in \(D[z]\). Interchange \(P,Q\) for the other equality.
This is the elementary exactness argument for a matrix factorization;
see Eisenbud \cite[Section~5]{Eisenbud}.

Let \(T=\coker P\) and \(K=\coker Q\) over \(R\). With the natural
quotients \(\pi_T,\pi_K\) the resulting sequences are
\begin{equation}\label{eq:two}
 0\to T\xrightarrow{i_T}R^2\xrightarrow{\pi_K}K\to0,\qquad
 0\to K\xrightarrow{i_K}R^2\xrightarrow{\pi_T}T\to0,
 \quad i_T[\xi]=Q\xi,\quad i_K[\xi]=P\xi .
\end{equation}
For the images \(u,v\) of the standard generators of \(T\),
\begin{equation}\label{eq:basis}
 zu=x^2v,\qquad z^{p-1}v=t x^{p-2}u,\qquad
              u,v,zv,\ldots,z^{p-2}v\quad\text{is a \(D\)-basis.}
\end{equation}
The relations show that the displayed elements generate \(T\) over \(D\).
Conversely, on the free \(D\)-module with these basis elements the two
relations and the successive shifts define \(z\). A full cycle acts as
\(t x^p=0\), giving the inverse model. In particular, \(x^{p-1}u\ne0\).

\subsection{Differentiation and stable vanishing}
A morphism is \emph{stably zero} if it factors through a projective
module. A \emph{constant} \(R\)-module means a module \(L_F=F\otimes_k L\)
for a \(B\)-module \(L\). Differentiate with \(x,y\) held fixed, so that
\(\partial_s z=x\). The two maps
\[
       a:T\to K,\quad [\xi]\mapsto[(\partial_sQ)\xi],\qquad
       b:K\to T,\quad [\xi]\mapsto[(\partial_tP)\xi]
\]
are well defined: differentiating \(QP=0\) gives
\((\partial_sQ)P=-Q(\partial_sP)\) in \(R\); the other verification
uses \(PQ=0\).

\begin{lemma}\label{lem:ghost}
For every constant module \(L_F\), composition with \(a\) kills
\(\underline{\Hom}_R(L_F,T)\), and composition with \(b\) kills
\(\underline{\Hom}_R(L_F,K)\) in the stable category.
\end{lemma}
\begin{proof}
For \(q:L_F\to T\), the matrices for \(x,y\) on the source and target of
\(i_T q:L_F\to R^2\) are constant in bases induced from \(k\).
Differentiating its intertwining equations shows that
\(\partial_s(i_Tq)\) is \(R\)-linear. For any \(F\)-linear lift
\(\widetilde q:L_F\to R^2\) of \(q\), use \(i_Tq=Q\widetilde q\) and
\(\pi_KQ=0\) to obtain
\[
                    aq=\pi_K\,\partial_s(i_Tq).
\]
The right hand side factors through \(R^2\). The proof for \(b\) uses
\(i_K,P,\partial_t\). The same conclusion holds on direct summands of
finite sums of constant modules.
\end{proof}

\begin{proposition}\label{prop:nonzero}
The composite \(ba:T\to T\) is nonzero in the stable category of \(R\).
\end{proposition}
\begin{proof}
The composite is induced by
\[
  (\partial_tP)(\partial_sQ)=
  \begin{pmatrix}0&-x^{p-2}\\0&0\end{pmatrix}
  \begin{pmatrix}(p-1)xz^{p-2}&0\\0&x\end{pmatrix}
  =\begin{pmatrix}0&-x^{p-1}\\0&0\end{pmatrix}.
\]
Suppose an endomorphism of \(T\) factors through a projective module.
Over the symmetric algebra \(R\) the intermediate module is injective.
The first map of the factorization therefore extends along \(i_T\), so
the endomorphism is \(c\,i_T\) for some \(c:R^2\to T\).
Writing \(w_1,w_2\) for the values of \(c\), the respective images of
\(u,v\) are
\[
             r=z^{p-1}w_1+x^2w_2,\qquad q=t x^{p-2}w_1+zw_2 .
\]
Write \([w]_e\) for the \(D\)-coefficient at \(e\) in
\eqref{eq:basis}. Set \(\alpha=[w_1]_u\), \(\beta=[w_2]_{z^{p-2}v}\).
The only contributions to the two coefficients in question give
\begin{equation}\label{eq:coeff}
     [r]_{z^{p-2}v}=x^2(\alpha+\beta),\qquad
     [q]_u=t x^{p-2}(\alpha+\beta)=t x^{p-4}[r]_{z^{p-2}v}.
\end{equation}
Here \(z^{p-1}u=x^2z^{p-2}v\), and \(z^{p-1}v=t x^{p-2}u\).
The exponent \(p-4\) is nonnegative. For \(ba\) the pair is
\((r,q)=(0,-x^{p-1}u)\), contradicting \eqref{eq:coeff}.
\end{proof}

\begin{corollary}\label{cor:large}
For \(p\ge5\) every generator-cogenerator \(N\) over \(B\) satisfies
\(\gldim\End_B(N)\ge4\).
\end{corollary}
\begin{proof}
Suppose the global dimension were at most three. By
Lemma~\ref{lem:base} and \eqref{eq:aus} there would be a short exact
sequence \(0\to N_1\to N_0\to T\to0\) over \(R\), with
\(N_0,N_1\in\add N_F\). In the stable category it induces the triangle
\[
                  N_1\to N_0\to T\xrightarrow{\delta}\Sigma N_1,
\]
where \(\Sigma\) is the inverse syzygy. Lemma~\ref{lem:ghost} kills the
composite \(N_0\to T\xrightarrow{a}K\), so \(a=h\delta\) stably for
some \(h:\Sigma N_1\to K\). Also \(\Sigma N_1\) is stably a direct
summand of a finite sum of constant modules. Indeed, extension of an
embedding of \(N\) into a free injective module and of its cokernel
sequence realizes \(\Sigma N_F\) as \((\Sigma N)_F\) stably. Applying
Lemma~\ref{lem:ghost} to \(h\) gives \(bh=0\) stably. This contradicts
Proposition~\ref{prop:nonzero}.
\end{proof}

\subsection{An Auslander generator}
Let \(D_0=k[w]/w^p\), \(U_i=D_0/(w^i)\), and \(U=\bigoplus_{i=1}^{p}U_i\).
Every \(D_0\)-module belongs to \(\add U\) by the Jordan normal form of
a nilpotent operator. Put \(\Lambda=\End_{D_0}(U)\). For
\(H=\Hom_{D_0}(U,-)\), any \(\Lambda\)-module has a projective
presentation \(H(V_1)\xrightarrow{H(f)}H(V_0)\to Z\to0\).
Its second syzygy \(H(\ker f)\) is again projective, giving
\(\gldim\Lambda\le2\). Since \(\Lambda/\radc\Lambda=k^p\), the simples
of \(\Lambda\otimes_k\Lambda\) are the outer tensor products of the simple
factor modules. Tensoring their projective resolutions gives
\(\gldim(\Lambda\otimes_k\Lambda)\le4\), the tensor product bound in this
split case \cite[Section~3]{Xi}. Now \(B=D_0\otimes_kD_0\) and
\(M_{\rm rect}=U\otimes_k U\), so \(\End_B(M_{\rm rect})=\Lambda\otimes_k\Lambda\).
The regular module is a summand of \(M_{\rm rect}\). Corollary~\ref{cor:large}
therefore proves equality. The \(p^2\) rectangles have distinct
annihilators and local endomorphism algebras, and their total dimension
is \(\bigl(p(p+1)/2\bigr)^2\).
In particular, for \(p=5\) the generator has 25 summands and dimension
225, and every generator-cogenerator has endomorphism algebra of global
dimension at least four.

\section{Characteristic three}\label{sec:small}
The composite in Proposition~\ref{prop:nonzero} actually factors
through \(R^2\) at \(p=3\). In the proof take \(w_1=-t^{-1}xu\),
\(w_2=0\). Then \(z^2w_1=-t^{-1}x^3zv=0\) and \(txw_1=-x^2u\), exactly the
required pair. To obtain the upper bound three we now construct a
one-step resolution for every module.

Set \(D_3=k[x]/x^3\) and \(B=D_3[y]/y^3\). An epimorphism chain is a
diagram of \(D_3\)-modules \(V=(V_0\xrightarrow{q_0}V_1
\xrightarrow{q_1}V_2)\) with both arrows surjective. Let \(E(V)\) be
the \(B\)-module on \(V_0\oplus V_1\oplus V_2\) on which \(x\) acts
componentwise and \(y\) acts by
\[
                (v_0,v_1,v_2)\longmapsto (0,q_0v_0,q_1v_1).
\]
Duality over \(k\) identifies the opposite of the chain category with
the category of pairs of nested invariant subspaces of a cube-zero
operator. Simson's classification gives finite representation type here
\cite[Theorem~1.3(F3)]{Simson}. Moore and Schmidmeier \cite[Sections~1.2 and~4.3]{MS}
record that this category has exactly 27 isomorphism classes of
indecomposable objects over any field. Choose representatives
\(V^{(1)},\ldots,V^{(27)}\) of the indecomposable epimorphism chains and
put \(H=\bigoplus_j E(V^{(j)})\).

\begin{proposition}\label{prop:flag}
Every \(B\)-module \(X\) has an \(H\)-resolution of length at most one.
In particular \(H\) is an Auslander generator for \(B\).
\end{proposition}
\begin{proof}
Write \(Y=yX\), \(Z=y^2X\). The arrows in \(X\twoheadrightarrow
Y\twoheadrightarrow Z\) are multiplication by \(y\). There is an
exact sequence
\begin{equation}\label{eq:flag}
 0\longrightarrow E(Y\twoheadrightarrow Z\twoheadrightarrow0)
  \xrightarrow{\ \iota\ } E(X\twoheadrightarrow Y\twoheadrightarrow Z)
  \xrightarrow{\ \epsilon\ } X\longrightarrow0
\end{equation}
in which \(\epsilon(a,b,c)=a+b+c\) and \(\iota(b,c)=(-b,b-c,c)\).
The formulas give exactness over \(D_3\). They commute with \(y\)
because \(yZ=0\); for example \(y\iota(b,c)=(0,-yb,yb)=\iota(0,yb)\).
Both terms before \(X\) belong to \(\add H\).

For a morphism \(f:E(V)\to X\), write \(f_i:V_i\to X\) for its
restrictions. The equations \(y f_i=f_{i+1}q_i\) and surjectivity of
the \(q_i\) imply \(f_i(V_i)\subseteq y^iX\). Thus the block-diagonal
map with entries \(f_0,f_1,f_2\), valued in \(X,Y,Z\) respectively,
is a \(B\)-linear lift of \(f\) through \(\epsilon\). This proves the
required Hom-exactness. The identity chain on \(D_3\) gives the regular
\(B\)-module, so \(B\in\add H\). Apply \eqref{eq:aus} for the upper
bound, and Oppermann's rank-two lower bound \cite[Corollary~1]{OppGroup}
for equality.
\end{proof}

\subsection{Completion over the two ground fields}
For both \(k=\F_p\) and \(k=\overline{\F}_p\), the large-prime lower
bound was proved over \(k(s,t)\) starting with an arbitrary module over
that particular \(k\). The prime-field rectangular generator extends to
the rectangular generator over the algebraic closure. In characteristic
three Proposition~\ref{prop:flag} applies to either field; alternatively
one can extend the concrete generator of Appendix~\ref{sec:certificate}
using Lemma~\ref{lem:base} and apply \cite[Corollary~1]{OppGroup} over
the algebraic closure. Finally, in characteristic two the group algebra
is the exterior algebra on a two-dimensional space over \(k\), and
Rouquier's theorem gives value three. This proves Theorem~\ref{thm:main}.

\appendix
\section{An explicit 135-dimensional generator in characteristic three}
\label{sec:certificate}
We describe the example from the supplied June 2026 manuscript
\cite[Sections~3--5]{Cert}, over \(k_0=\F_3\). This calculation identifies
a concrete module of small dimension; the proof of
Proposition~\ref{prop:flag} is independent of it.
Set \(A=k_0[x,y]/(x^3,y^3)\), \(U_i=k_0[w]/w^i\), \(U_0=0\), and
\(R_{ij}=U_i\otimes_{k_0}U_j\). For \(i=1,2\), let
\(\beta_i:U_{i-1}\oplus U_{i+1}\to U_i\) be the sum of multiplication
by \(w\) from the shorter block and the negative quotient map from the
longer block. For \(1\le i,j\le2\) define
\[
 K_{ij}=\ker\!\left[
 \big((U_{i-1}\oplus U_{i+1})\otimes U_j\big)
 \oplus\big(U_i\otimes(U_{j-1}\oplus U_{j+1})\big)
 \xrightarrow{\,(\beta_i\otimes1,\ 1\otimes\beta_j)\,}R_{ij}
 \right].
\]
Each map is surjective, so \(\dim K_{ij}=3ij\). Write \(D_kK_{ij}\)
for vector-space duality with the transposed \(x,y\) actions.

The other four summands are denoted by \(P_{ij}\), as in \cite{Cert}.
In the following array \(r\mapsto v\) specifies the image of \(e_r\)
in a numbered basis. All unlisted images vanish. On \(P_{21}\) exchange
the actions of \(x\) and \(y\) on \(P_{12}\).
\begin{center}\small
\begin{tabular}{@{}lcl@{}}
\toprule
Module (dimension)&Action&Nonzero images\\
\midrule
\(P_{11}\) (8)&\(x\)&\(2\mapsto-e_4,\ 3\mapsto e_2,\ 7\mapsto e_4,\ 8\mapsto e_1+e_5\)\\
 &\(y\)&\(5\mapsto e_4,\ 6\mapsto e_5,\ 8\mapsto e_7\)\\[2pt]
\(P_{12}\) (13)&\(x\)&\(1\mapsto e_2,\ 2\mapsto e_3,\ 6\mapsto e_5,\ 8\mapsto-e_{10},\ 9\mapsto e_8,\)\\
 &&\(12\mapsto e_5+e_{10},\ 13\mapsto e_4+e_{11}\)\\
 &\(y\)&\(4\mapsto e_5,\ 8\mapsto-e_2,\ 9\mapsto-e_1,\ 10\mapsto e_3,\ 11\mapsto e_{10},\)\\
 &&\(12\mapsto e_2-e_7,\ 13\mapsto e_{12}\)\\[2pt]
\(P_{22}\) (11)&\(x\)&\(1\mapsto e_3,\ 2\mapsto e_4,\ 5\mapsto e_2+e_6,\ 7\mapsto e_8,\ 9\mapsto-e_2-e_{10}\)\\
 &\(y\)&\(1\mapsto e_2,\ 3\mapsto e_4,\ 9\mapsto e_7,\ 10\mapsto-e_8,\ 11\mapsto e_{10}\)\\
\bottomrule
\end{tabular}
\end{center}
The proposed module is
\[
  M_3=\bigoplus_{1\le i,j\le3}R_{ij}\ \oplus\
      \bigoplus_{1\le i,j\le2}(K_{ij}\oplus D_kK_{ij}\oplus P_{ij}).
\]
It contains \(A=R_{33}\), and its dimension is \(36+27+27+45=135\).

\begin{proposition}
The module \(M_3\) is split basic and \(\gldim\End_A(M_3)=3\).
Its scalar extension is an Auslander generator over \(\overline{\F}_3\).
\end{proposition}
\begin{proof}[Computer-assisted proof]
Let \(\mathcal C=\add M_3\) and \(H_T=\Hom_A(-,T)|_{\mathcal C}\).
The calculation takes place over \(\F_3\). For each pair of summands it
finds a basis of the Hom-space by solving the two intertwining equations.
For each endomorphism ring it identifies a codimension-one subspace
annihilated by a scalar-part functional taking \(1\) to \(1\). Products
of elements of this subspace act jointly nilpotently on the top, hence
on the module. Every element with nonzero scalar part is invertible,
so the subspace is the radical. Compositions between distinct summands
have zero scalar part. These checks certify the split basic assertion.

For each summand \(T\), take a basis of the categorical radical modulo
its square on all maps into \(T\). The resulting map between representable
functors covers \(\radc H_T\). For each successive kernel \(\mathcal K\),
form its top at every summand \(S\) by taking
\(\mathcal K(S)/\sum_a\im\mathcal K(a)\), where \(a\) runs through
irreducible maps out of \(S\). Lifting bases gives a minimal projective
cover by Yoneda's lemma and Nakayama's lemma. The program checks
the image of each differential on each of the 21 evaluation objects.
In degree three it checks that the image equals the kernel and that the
map is injective. Testing on the additive generator suffices for
exactness of these functors.

The following table gives the terms of each minimal resolution. The row
indexed by \(T\) has degree-zero term \(H_T\) and simple quotient
\(H_T/\radc H_T\). Each subsequent column lists the representing
objects of the indicated projective term. In the table
\(D_{ij}=D_kK_{ij}\), a coefficient denotes multiplicity, and a dash
denotes zero.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
\(T\)&Degree 1&Degree 2&Degree 3\\
\midrule
\(R_{11}\) & \(K_{12}\oplus K_{21}\oplus P_{12}\oplus P_{21}\) & \(K_{11}\oplus 2D_{11}\oplus 3D_{22}\) & \(P_{11}\)\\
\(R_{12}\) & \(K_{11}\oplus K_{22}\oplus P_{11}\oplus P_{22}\) & \(R_{33}\oplus K_{12}\oplus 2D_{12}\oplus 3D_{21}\) & \(P_{12}\)\\
\(R_{13}\) & \(K_{12}\) & \(D_{11}\) & ---\\
\(R_{21}\) & \(K_{11}\oplus K_{22}\oplus P_{11}\oplus P_{22}\) & \(R_{33}\oplus K_{21}\oplus 3D_{12}\oplus 2D_{21}\) & \(P_{21}\)\\
\(R_{22}\) & \(K_{12}\oplus K_{21}\oplus P_{12}\oplus P_{21}\) & \(K_{22}\oplus 3D_{11}\oplus 2D_{22}\) & \(P_{22}\)\\
\(R_{23}\) & \(K_{22}\) & \(D_{21}\) & ---\\
\(R_{31}\) & \(K_{21}\) & \(D_{11}\) & ---\\
\(R_{32}\) & \(K_{22}\) & \(D_{12}\) & ---\\
\(R_{33}\) & \(P_{12}\oplus P_{21}\) & \(2D_{11}\oplus D_{22}\) & ---\\
\addlinespace[2pt]
\(K_{11}\) & \(P_{11}\) & \(R_{13}\oplus R_{31}\oplus P_{12}\oplus P_{21}\) & \(D_{11}\oplus 2D_{22}\)\\
\(K_{12}\) & \(P_{12}\) & \(R_{32}\oplus P_{11}\oplus P_{22}\) & \(D_{12}\oplus 2D_{21}\)\\
\(K_{21}\) & \(P_{21}\) & \(R_{23}\oplus P_{11}\oplus P_{22}\) & \(2D_{12}\oplus D_{21}\)\\
\(K_{22}\) & \(R_{33}\oplus P_{22}\) & \(P_{12}\oplus P_{21}\) & \(2D_{11}\oplus D_{22}\)\\
\addlinespace[2pt]
\(D_{11}\) & \(R_{12}\oplus R_{21}\oplus P_{22}\) & \(D_{12}\oplus D_{21}\) & ---\\
\(D_{12}\) & \(R_{11}\oplus R_{13}\oplus R_{22}\oplus P_{21}\) & \(D_{11}\oplus D_{22}\) & ---\\
\(D_{21}\) & \(R_{11}\oplus R_{22}\oplus R_{31}\oplus P_{12}\) & \(D_{11}\oplus D_{22}\) & ---\\
\(D_{22}\) & \(R_{12}\oplus R_{21}\oplus R_{23}\oplus R_{32}\oplus P_{11}\) & \(D_{12}\oplus D_{21}\) & ---\\
\addlinespace[2pt]
\(P_{11}\) & \(D_{12}\oplus D_{21}\) & \(R_{22}\) & ---\\
\(P_{12}\) & \(D_{11}\oplus D_{22}\) & \(R_{21}\) & ---\\
\(P_{21}\) & \(D_{11}\oplus D_{22}\) & \(R_{12}\) & ---\\
\(P_{22}\) & \(D_{12}\oplus D_{21}\) & \(R_{11}\) & ---\\
\bottomrule
\end{tabular}
\end{center}
Thirteen simples have projective dimension two, and eight have projective
dimension three.
The four rectangular terms of projective dimension three are those with
\(i,j\le2\). The endomorphism algebra has dimension 3193; the sum of the
dimensions of the irreducible-morphism spaces is 51. The original verifier in \cite{Cert} records \(3\cdot21^2=1323\) successful objectwise checks. The
global dimension is the maximum of the projective dimensions of the
simple modules. The last assertion follows from Lemma~\ref{lem:base}
and the rank-two lower bound.
\end{proof}

\subsection*{Reproducibility}
The deterministic verifier printed in the appendix to \cite{Cert} was
rerun over \(\F_3\). The recovered Python source and the resulting JSON
certificate matched the SHA-256 digests in that manuscript byte for byte.
An independent calculation also reproduced the projective summands in
every degree for each of the 21 simple modules. The SHA-256 digest of
the original JSON certificate is
\begin{center}\footnotesize\ttfamily
42b89ca8e5f5412bbff394349671ce1dcebc07349544ee1698f85319a53e7ed8.
\end{center}
This copy includes a reconstructed independent verifier. It starts from
the module actions and can be run with Python~3 and NumPy. Its source is
appended after \verb|\end{document}| in the \LaTeX{} file. The PDF
also carries the verifier and the table of projective resolutions as
attachments. To extract and run the verifier from the source file:
\begin{verbatim}
sed '1,/^%%BEGIN-P3-VERIFIER$/d' representation-dimension.tex \
    > verify_p3.py
python verify_p3.py
\end{verbatim}

\subsection*{Acknowledgments and provenance}
The contributor supplied the rank-three derivative argument \cite{Note}
and two unpublished characteristic-three drafts developed in conversations
with ChatGPT. The explicit example reproduced here is from \cite{Cert}.
The present manuscript was also prepared with ChatGPT assistance.

\end{document}